\documentclass[11pt,a4paper]{article}
\usepackage[margin=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\IfFileExists{microtype.sty}{\usepackage{microtype}}{}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Complete embeddings of row and column sums at every sublinear power}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\op}{\mathrm{op}}
\newcommand{\cb}{\mathrm{cb}}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\diag}{diag}
\title{Complete embeddings of row and column sums\\at every sublinear power}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\vspace{-2em}
\begin{abstract}
For every $0<\alpha<1$, every positive integer $n$ and every
$1\le q<2$, the operator space $R_{q,k}+C_{q,k}$ with
$k=\lfloor n^\alpha\rfloor$ embeds completely isomorphically in
$\ell_q^n$ with distortion bounded in terms of $\alpha$ alone.
This answers the power-exponent question following Theorem~1.13
of Pisier's paper on non-commutative Khintchine inequalities.
We construct a scalar system that works for rectangular matrix
coefficients of all sizes. Local fourth moments detect energy at
small singular values. Sparse signed convolutions reduce the
upper cutoff for the remaining singular values. A trace-norm
estimate and a dyadic lifting argument then give the complete
embeddings, including the endpoint $q=1$.
The question of dimension proportional to $n$ remains open here.
\end{abstract}

\section{The dimension problem}

All spaces are complex. We use the natural operator space structures
on the Schatten classes $S_q$ and on $\ell_q^n$ with counting measure.
Let $R_{q,k}$ and $C_{q,k}$ be spanned in $S_q$ by the first $k$
matrix units in the first row and column, respectively. With the
convention of \cite[pp.~13--14]{P}, write
\[
 E_{q,k}=R_{q,k}+C_{q,k}
   =(R_{q,k}\oplus_\infty C_{q,k})/
   \{(v,-v^{\mathsf T}):v\in R_{q,k}\}.
\]
Here the transpose is complex linear. At each matrix level the
direct sum has the maximum norm, and we take the corresponding
quotient norm. Addition of the two coordinate vectors identifies
the quotient linearly with $\C^k$. For a linear injection $u$,
its complete distortion is $\|u\|_{\cb}\|u^{-1}\|_{\cb}$, with
the induced structure on the image. Each cb norm is the supremum
of the operator norms of all matrix amplifications.

Using Fourier sets of Harcharras \cite{H}, Pisier
\cite[Theorem~1.13]{P} obtained dimension $\lfloor\sqrt n\rfloor$.
He asked whether one could replace $1/2$ by any fixed exponent
strictly below one, and whether one could reach a fixed positive
proportion. We answer the first of these two questions.

\begin{theorem}\label{thm:main}
Fix $0<\alpha<1$. For every $n\ge1$ and $1\le q<2$ there exists
a linear embedding
\[
 E_{q,\lfloor n^\alpha\rfloor}\longrightarrow\ell_q^n
\]
of complete distortion at most $C_\alpha<\infty$.
\end{theorem}

A single global fourth-moment estimate cannot give the required
dimensions. Indeed, for $k$ orthonormal functions on a uniform set
of $M$ points, some row of their value matrix has squared Euclidean
norm at least $k$. A unit vector of coefficients aligned with that
row gives fourth moment at least $k^2/M$. We use fourth moments
only for local combinations of matrices whose singular values
have been cut off at a scale set by the size of the combination.
For an earlier use of fourth moments and truncation in the
Rademacher quotient problem, see Haagerup and Musat
\cite[proof of Proposition~2.12]{HM}.

For a scalar matrix $F$ with $k$ columns, write
$(FX)_s=\sum_i F_{si}X_i$. We call $F$ normalized if its columns
are orthonormal for the uniform probability measure on its rows.
For a tuple of $D\times E$ complex matrices define
\[
 A_X=\Big(\sum_i X_iX_i^*\Big)^{1/2},\qquad
 B_X=\Big(\sum_i X_i^*X_i\Big)^{1/2}.
\]
The trace $\Tr$ is unnormalized. The key estimate for a normalized
matrix $F$ is
\begin{equation}\label{eq:R}
 A_X=I_D,\quad B_X\le I_E
 \quad\Longrightarrow\quad \E_s\Tr|(FX)_s|\ge cD
 \qquad(D,E\ge1).
\end{equation}
The same $F$ and $c$ must work for all $D,E$. Section~\ref{sec:array}
constructs such matrices on $O_r(k^{1+3/r}\log(2k)^{r+1})$ points
for each fixed positive integer $r$. Section~\ref{sec:transfer}
explains why \eqref{eq:R} suffices for all $q$ in the theorem.

\section{Sparse scalar convolutions}\label{sec:conv}

Coordinate arrays in this section have the mean square norm. For
a rectangular matrix acting on arrays, the domain and range each
use their own uniform probability measure.

\begin{lemma}\label{lem:convolution}
Let $r,k,b\ge1$ be integers with $b\le k$, and let $\eps>0$.
There is an integer $1\le C\le D_{r,\eps}\log(2k)$ with the
following property. For each $N=kC^t$, $0\le t\le r$, there is a
real $CN$ by $N$ matrix $U$ having exactly $b$ nonzero entries
per row, each equal to $\pm b^{-1/2}$, such that
\begin{equation}\label{eq:U}
 \tfrac12\|f\|_2^2\le\|Uf\|_2^2\le 2\|f\|_2^2 .
\end{equation}
The matrix $P$ with $P_{ji}=|U_{ji}|^2$ preserves constants and
means, and
\begin{equation}\label{eq:P}
 \|Pf\|_2^2\le(1+\eps)b^{-1}\|f\|_2^2\qquad(\E f=0).
\end{equation}
Both estimates hold also for Hilbert-space-valued arrays.
\end{lemma}

\begin{proof}
Take $C$ independent uniform subsets $S_a$ of size $b$ in the cyclic
group of order $N$. Use independent symmetric signs $\eta_{aj}$
for the selected elements. Put
\[
 (Uf)(a,x)=b^{-1/2}\sum_{j\in S_a}\eta_{aj}f(x+j),\qquad
 (Pf)(a,x)=b^{-1}\sum_{j\in S_a}f(x+j).
\]
The two preservation properties are immediate. Distinct characters
have orthogonal images even for each fixed $a$. For a character
$\chi$, the squared norms of its images are the averages over $a$
of $Z_a$ and $W_a/b$, respectively, where
\[
 Z_a=b^{-1}\Big|\sum_{j\in S_a}\eta_{aj}\chi(j)\Big|^2,\qquad
 W_a=b^{-1}\Big|\sum_{j\in S_a}\chi(j)\Big|^2.
\]
We have $\E Z_a=1$. We need $W_a$ only for nontrivial $\chi$,
when $N\ge2$. Expanding the square and averaging over ordered
distinct pairs gives $\E W_a=1-(b-1)/(N-1)\le1$.

In either case, for the variable $X=Z_a$ or $W_a$ under consideration,
\[
 \Pr\{X>u\}\le4e^{-u/16}\qquad (u\ge0).
\]
For the signed sum condition on the subset. For the unsigned sum
with $b<N$, reveal a uniform ordered sample without replacement.
For either real or imaginary part, the increment at reveal $j$ of
the conditional expectation of the final sum is the new value minus
the previously remaining population mean, times $(N-b)/(N-j)$.
In both models the differences have absolute value at most $2$ and
the sums are centered. By convexity, the exponential moment of a
centered variable in $[-2,2]$ at $z\in\mathbb R$ is at most
$\cosh(2z)\le e^{2z^2}$. Iterating the conditional bound and using
exponential Markov gives two-sided tail $2e^{-v^2/(8b)}$ at $v$.
Take $v=\sqrt{bu/2}$ for the two components. When $b=N$ the
unsigned sum for nontrivial $\chi$ is zero.

Integration and Jensen's inequality give
$\E|X-\E X|^p\le4\cdot32^p p!$ for integers $p\ge2$.
For $|z|\le1/64$ the exponential series therefore yields
$\E\exp(z(X-\E X))\le\exp(8192z^2)$.
At $x=\min(1/2,\eps)$ apply exponential Markov with parameters
$\pm x/16384$ to the sum of $C$ centered independent copies.
The probability that the mean deviates by more than $x$ is at
most $2e^{-Cx^2/32768}$. A union bound over the two tests and
all frequencies gives failure probability at most $4Ne^{-\lambda C}$
where $\lambda=x^2/32768$.

Set $D=(32(r+1)/\lambda)^2$, $C=\lceil D\log(2k)\rceil$ and
$D_{r,\eps}=D+2$. Since $C\ge D/2$ and $\log C\le\sqrt C$,
\[
 \log(4N)\le 2\log(2k)+r\log C\le 2C/D+r\sqrt C<\lambda C.
\]
Hence for this same $C$ one can make a successful choice separately
at each required size. This proves the scalar assertions by Fourier
orthogonality. Summing in an orthonormal basis gives the Hilbert
space case.
\end{proof}

\section{A scalar system for all matrix sizes}\label{sec:array}

\begin{proposition}\label{prop:array}
For every integer $r\ge1$ and every $k\ge1$ there is a normalized
matrix $F$ with $k$ columns and at most
\[
 64(r+1)k^{1+3/r}\big[D_{r,\eps}\log(2k)\big]^{r+1}
\]
rows satisfying \eqref{eq:R} with $c=h_r>0$. The parameters
$\eps$ and $h_r$ depend only on $r$ and are specified below.
\end{proposition}

Fix $k,r$, and take
\begin{align*}
 b&=\lceil k^{1/r}\rceil,&\Gamma&=2^r,&
 e_*&=\frac{1}{(r+1)\Gamma^2},&
 \sigma&=\frac{\sqrt{e_*}}{100\Gamma^2},\\
 \eps&=\frac{\sigma^4}{2\Gamma},&
 K&=\frac{2\Gamma}{\sigma^2},&
 L&=K\sqrt b .
\end{align*}
Define
\begin{equation}\label{eq:h}
 J=2\big[\Gamma^2+(1+\eps)K^2\Gamma\big],\qquad
 h_r=\frac{\sigma^4}{\sqrt{r+1}\sqrt{J\Gamma}}.
\end{equation}
With $C$ from Lemma~\ref{lem:convolution}, put $N_t=kC^t$.
For $0\le t\le r$ fix a choice $U_t,P_t$ of those matrices
from length $N_t$ to length $N_{t+1}$.

In this section set $\tau=\Tr/D$ even for matrices of sizes
other than $D$, where $D$ denotes the row dimension in
\eqref{eq:R}. For a matrix array $X=(X_i)$ use
\[
 \|X\|_p=(\E_i\tau |X_i|^p)^{1/p}
\]
with uniform average over the current index set. This common trace
factor preserves the usual Schatten H\"older inequalities.
We write $\|\cdot\|_{\op}$ for the ordinary operator norm.
Our two local estimates will be applied to $D\times E$ matrix
arrays satisfying
\begin{equation}\label{eq:cov}
 \E_i X_iX_i^*\le\Gamma I_D,\qquad
 \E_i X_i^*X_i\le\Gamma I_E .
\end{equation}
In particular $\|X\|_2^2\le\Gamma$. These bounds persist if
singular values are reduced with the same singular vectors.

\subsection{Energy below the cutoff}

At a fixed layer abbreviate $U=U_t$, $P=P_t$. Write
$S_j=\{i:U_{ji}\ne0\}$ and order its elements as $i(j,a)$,
$1\le a\le b$. For $z$ uniform on $\mathbb Z/(8b^3)$ let
\[
 \chi_a(z)=\exp\big(2\pi\mathrm i(a+2ba^2)z/(8b^3)\big),\qquad
 (F_t X)_{j,z}=b^{-1/2}\sum_{a=1}^b\chi_a(z)X_{i(j,a)}.
\]
The frequencies are distinct and their pair sums agree modulo
$8b^3$ only for equal unordered pairs with multiplicities.
Indeed each sum is at most $2b+4b^3<8b^3$, so equality holds over
the integers. Reducing modulo $2b$ gives equality of the index
sums, since their difference has absolute value less than $2b$.
The sums of squares agree as well, proving the assertion.
Orthogonality of the characters and preservation of means by $P$
show that $F_t$ preserves the mean square norm and its inner product.

\begin{lemma}\label{lem:small}
Let $X$ satisfy \eqref{eq:cov}. Obtain $Y_i$ by reducing singular
values of $X_i$ with the same singular vectors, leaving every value
in $[0,L]$. If $\lambda=\|Y\|_2^2$, then
\[
 \|F_tY\|_4^4\le J,\qquad \|F_t X\|_1\ge\lambda^2/\sqrt{J\Gamma}.
\]
\end{lemma}
\begin{proof}
Put $A_i=Y_i^*Y_i$ and $B_i=Y_iY_i^*$. The two possible pairings
in the character average yield
\[
 \|F_tY\|_4^4\le
 \E_j\tau\big((P A)_j^2\big)+\E_j\tau\big((P B)_j^2\big).
\]
The terms with all indices equal have been counted twice on the
right and are nonnegative. By \eqref{eq:cov} the means of $A_i$
and $B_i$ have operator norm at most $\Gamma$ and equal
$\tau$-trace at most $\Gamma$. Subtracting the mean, using
\eqref{eq:P} and $A_i^2\le L^2 A_i$, we get
\[
 \E_j\tau\big((P A)_j^2\big)
 \le \tau\big((\E_i A_i)^2\big)+
       \frac{1+\eps}{b}\E_i\tau(A_i^2)
 \le\Gamma^2+(1+\eps)K^2\Gamma.
\]
The bound for $B$ is identical. Finally, alignment of singular
vectors, preservation of the inner product, H\"older's inequality
and interpolation give
\begin{align*}
 \lambda
 &\le \operatorname{Re}\E_i\tau(Y_i^* X_i)
 \le \|F_tY\|_4\,\|F_tX\|_{4/3}\\
 &\le J^{1/4}\|F_t X\|_1^{1/2}\|F_t X\|_2^{1/2}.
\end{align*}
Since $\|F_t X\|_2\le\sqrt\Gamma$, the conclusion follows.
\end{proof}

\subsection{Reducing the upper cutoff}

Given a common positive approximation to two Gram matrices,
the next estimate converts Hilbert--Schmidt error into a cutoff on
their product. Write $\|Z\|_{\mathrm F}^2=\Tr Z^*Z$.

\begin{lemma}\label{lem:product}
Suppose $A,B$ have the same number of columns, $0\le D'\le H I$,
and $e_A=\|A^*A-D'\|_{\mathrm F}$, $e_B=\|B^*B-D'\|_{\mathrm F}$.
There is a matrix $W$ with
\[
 \|W\|_{\op}\le 2H,\qquad
 \|AB^*-W\|_{\mathrm F}^2\le 2(e_A^2+e_B^2).
\]
\end{lemma}
\begin{proof}
Let $P_0$ be the left singular projection of $AB^*$ at singular
values greater than $2H$, and put $W=(I-P_0)AB^*$.
Write $p=\rank P_0$, $R=A^*P_0A$, $u=\|R\|_{\mathrm F}$ and
$a=H\sqrt p$. Then $0\le R\le A^*A$, $\Tr R\le\sqrt p\,u$,
so
\[
 u^2\le\Tr(R A^*A)\le u(a+e_A).
\]
Thus $u\le a+e_A$, including the case $u=0$. The squared error
$T=\|P_0 AB^*\|_{\mathrm F}^2$ satisfies
\[
 4a^2\le T=\Tr(R B^*B)\le u(a+e_B)
 \le(a+e_A)(a+e_B)\le 2a^2+e_A^2+e_B^2.
\]
Subtracting $T/2$ gives the result.
\end{proof}

\begin{lemma}[Sparse mixing]\label{lem:large}
Let $Z$ satisfy \eqref{eq:cov}, with each nonzero singular value
in $[L,H]$. There is an array $W$ satisfying
\begin{equation}\label{eq:large}
 \max_j\|W_j\|_{\op}\le 2H/\sqrt b,\qquad
 \|UZ-W\|_2^2\le 4\Delta,\qquad
 \Delta=b(\Gamma/L)^2+\eps\Gamma.
\end{equation}
Here $H\ge0$, and the claim includes an empty interval. In this
lemma only the support sizes and phases of $U$, the preservation
properties of $P$ and \eqref{eq:P} are needed.
\end{lemma}
\begin{proof}
Set $R_i=|Z_i^*|$, $Q_i=|Z_i|$. Since $R_i\le R_i^2/L$, the
mean of $R_i$ has operator norm and $\tau$-trace at most
$\Gamma/L$. Both bounds hold for $Q_i$ too, since
$\tau(Q_i^2)=\tau(R_i^2)$ and \eqref{eq:cov} controls both sides.
By \eqref{eq:P} applied after subtracting the mean,
\begin{align}
 \E_j\sum_{\substack{i,l\in S_j\\ i\ne l}}\tau(R_iR_l)
 &=b^2\E_j\tau\big((P R)_j^2\big)-b\E_i\tau(R_i^2)\notag\\
 &\le b^2\Gamma^2/L^2+\eps b\,\E_i\tau(R_i^2)
 \le b\Delta .\label{eq:cross}
\end{align}
The subtraction in the first line is exact because $P$ preserves
means. The same calculation applies to the $Q_i$.

Write $Z_i=u_i D_i v_i^*$ by singular value decomposition, with
$D_i$ nonnegative diagonal of size $\min(D,E)$ and $u_i,v_i$
isometries. For each $j$ concatenate horizontally in the order
chosen on $S_j$ to form
\[
 A_j=[\,\sqrt b\,U_{ji}u_i D_i^{1/2}\,]_{i\in S_j},\qquad
 B_j=[\,v_i D_i^{1/2}\,]_{i\in S_j},\qquad
 D'_j=\diag_{i\in S_j}D_i .
\]
Thus $(UZ)_j=b^{-1/2}A_j B_j^*$ and $0\le D'_j\le H I$.
In $A_j^*A_j-D'_j$ the diagonal blocks vanish. For $i\ne l$,
the squared Frobenius norm of block $(i,l)$ is $\Tr(R_iR_l)$,
since the phases have modulus one. The corresponding quantity for
$B_j^*B_j-D'_j$ is $\Tr(Q_iQ_l)$. By \eqref{eq:cross} each mean
squared Frobenius error is at most $Db\Delta$.
Apply Lemma~\ref{lem:product} at each $j$, divide the resulting
matrix by $\sqrt b$ and average the squared errors with trace
factor $1/D$. This proves \eqref{eq:large}.
\end{proof}

\subsection{Iteration and normalization}

\begin{proof}[Proof of Proposition~\ref{prop:array}]
Set $T_0=I_k$, $T_{t+1}=U_tT_t$. Use the $r+1$ arrays $F_t T_t$
with equal total weight for each layer. Concretely, at layer $t$
replicate every row exactly $C^{r-t}$ times, so that the total
number of rows is
\[
 M=8b^3(r+1)N_{r+1}.
\]
Let $A$ be the matrix of the replicated rows multiplied by
$\sqrt k$. For $S=M^{-1} A^*A$ we have
\begin{equation}\label{eq:S}
 \frac{1}{r+1}I_k\le S\le \Gamma I_k .
\end{equation}
Indeed, $F_t$ is an isometry for mean square norms,
\eqref{eq:U} gives the upper bound, and the term $t=0$ alone
gives the lower bound. The factor $\sqrt k$ converts the mean
square input norm to the Euclidean norm on $\C^k$. Thus
$F=A S^{-1/2}$ is normalized. Since $b\le2k^{1/r}$, the bound
on $M$ follows from Lemma~\ref{lem:convolution}.

Let $y$ satisfy $A_y=I_D$ and $B_y\le I_E$. Define
\[
 X^{(0)}=\sqrt{k/(r+1)}\,S^{-1/2}y,\qquad
 X^{(t)}=T_t X^{(0)} \quad (0\le t\le r),
\]
where scalar matrices act on the tuple index. By \eqref{eq:S},
\eqref{eq:cov} holds initially with constant $1$ in place of
$\Gamma$. To see this apply the Euclidean upper bound to the
arrays $y_i v$ and $y_i^*w$ for any vectors $v,w$, using the
conjugate scalar matrix on the latter array. Also
$\|X^{(0)}\|_2^2\ge1/((r+1)\Gamma)$ since
$\sum_i\tau y_i y_i^*=1$. By \eqref{eq:U}, at each layer
\eqref{eq:cov} holds with $\Gamma$ and
$\|X^{(t)}\|_2^2\ge e_*$. Initially every operator norm is
at most $\sqrt k$ by the upper bound on the average of
$X^{(0)}_i(X^{(0)}_i)^*$.

Set $H_t=2^t\sqrt k\,b^{-t/2}$. At level $t$ replace each singular
value $s$ of $X^{(t)}$ by $\min(s,H_t)$, obtaining $V^{(t)}$.
Let $a_t=\|X^{(t)}-V^{(t)}\|_2$. This is the minimum distance to
arrays whose operator norms are at most $H_t$. In singular vector
coordinates every competitor has diagonal entries of modulus at
most $H_t$, so the diagonal alone gives this lower bound on the
squared distance. Split $V^{(t)}=Y^{(t)}+Z^{(t)}$ according as
its singular values are at most $L$ or greater than $L$.
Both parts satisfy \eqref{eq:cov}.

Suppose $\|Y^{(t)}\|_2<\sigma$ for $0\le t<r$.
In Lemma~\ref{lem:large} we have
$\Delta=\Gamma^2/K^2+\eps\Gamma\le\sigma^4$.
Apply it to $Z^{(t)}$ at $H=H_t$. Since
$H_{t+1}=2H_t/\sqrt b$, the minimizing property and \eqref{eq:U}
give
\[
 a_{t+1}\le\sqrt2(a_t+\sigma)+2\sigma^2
 \le 2a_t+6\Gamma\sigma .
\]
As $a_0=0$, we obtain
$a_r\le 6\Gamma(2^r-1)\sigma<\sqrt{e_*}/2$.
But $b^r\ge k$ gives $H_r\le\Gamma<L$. Thus
$Y^{(r)}=V^{(r)}$ and
$\|Y^{(r)}\|_2\ge\sqrt{e_*}-a_r\ge\sigma$.
Consequently some layer $0\le t\le r$ always has
$\|Y^{(t)}\|_2^2\ge\sigma^2$.

At this layer Lemma~\ref{lem:small} gives
$\|F_t X^{(t)}\|_1\ge\sigma^4/\sqrt{J\Gamma}$.
The array $Fy$ includes \emph{every} layer, with values
$\sqrt{r+1}\,F_t X^{(t)}$ and equal total weights. Its mean
trace norm divided by $D$ is at least $h_r$ as in \eqref{eq:h}.
Thus \eqref{eq:R} holds with one fixed scalar matrix for all tuples.
\end{proof}

\section{From the trace estimate to complete embeddings}
\label{sec:transfer}

We return to ordinary unnormalized Schatten norms, writing
$\|T\|_q$ for the $\ell_q$ norm of the singular values of $T$,
and $\|T\|_\infty=\|T\|_{\op}$. The dimension letters in this
section are independent of the construction.

\begin{proposition}\label{prop:transfer}
Let $F$ have $M$ rows, $F^*F=MI_k$, and suppose \eqref{eq:R}
holds with $0<c\le1$. Write $L_0=16/c^2$ and
$\kappa=c^3/(1024L_0^2)$. For every $1\le q<2$ the map
$u_q(x)=M^{-1/q}Fx$ from $E_{q,k}$ to $\ell_q^M$ satisfies
\[
 \|u_q\|_{\cb}\le 2,\qquad
 \|u_q^{-1}\|_{\cb}\le
 \begin{cases}
  \kappa^{-1} & q=1,\\
  8\,2^{1/p}\kappa^{-1}&1<q<2,\quad 1/p+1/q=1.
 \end{cases}
\]
\end{proposition}

\subsection{The matrix norm test}

For $d\times d$ matrix coefficients let
\[
 K_q(X)=\inf_{X=V+W}\big(\|A_V\|_q+\|B_W\|_q\big),\qquad
 H_p(Z)=\max(\|A_Z\|_p,\|B_Z\|_p),
\]
where $1/p+1/q=1$. Under the pairing
$\langle Z,X\rangle=\sum_i\Tr Z_i^*X_i$ the dual of $K_q$ is
$H_p$. Indeed each component has the corresponding dual norm by
rectangular Schatten duality, and a functional is contractive on
the sum exactly when it is contractive on both components.

Write $S_q^d[G]$ for the vector-valued Schatten space. We use
the matrix-unit identification, the cb norm test by $S_q^d[-]$
uniformly in $d$, preservation of complete isometries and
complete quotients, and the Fubini identification. See
\cite[Theorems~1.4.2, 1.4.3 and 1.4.5]{CDG} and
\cite[Sec.~9.5]{Book}. At $q=1$ we use entrywise duality for $S_1$,
equivalently the opposite predual with trace pairing. Thus
$R_1=C$ and $C_1=R$ in the canonical bases
\cite[Sec.~9, p.~1410]{P14}. The natural $\ell_q^M$ is the diagonal
subspace of $S_q^M$ by interpolation of the diagonal inclusion
and projection, complete contractions at $\infty$ and $1$ by
diagonal unitary averaging and duality.

By preservation of complete isometries and Fubini, the
$S_q^d[-]$ norms for the diagonal, row and column spaces are the
ordinary Schatten norms of a block diagonal, block row and block
column matrix, respectively. For the last two these are precisely
$\|A_X\|_q$ and $\|B_X\|_q$. If $\mathcal E_q(X)$ denotes the
norm in $S_q^d[E_{q,k}]$, then
\begin{equation}\label{eq:equiv}
 \tfrac12 K_q(X)\le\mathcal E_q(X)\le K_q(X).
\end{equation}
Indeed, preservation of complete quotients allows us to take the
infimum over lifts $(V,W)$ with $V+W=X$. The two coordinate
projections of the direct sum are complete contractions, giving
the lower estimate by the maximum of the two component norms.
The two inclusions are complete contractions, giving the upper
estimate by their sum. This argument requires no formula for the
norm of $S_q^d[-]$ on an $\ell_\infty$ direct sum.

The norm after applying $u_q$ entrywise is
\[
 \|FX\|_{L_q(S_q)}=\big(\E_s\|(FX)_s\|_q^q\big)^{1/q}.
\]
Since $\E_s(FX)_s(FX)_s^*=A_X^2$ and
$\E_s(FX)_s^*(FX)_s=B_X^2$, concavity of the trace of the
$q/2$ power gives an upper bound by
$\min(\|A_X\|_q,\|B_X\|_q)$. For this concavity, diagonalize the
mean and apply scalar Jensen to its diagonal entries, then again
to each summand in its own spectral decomposition. Applying the
two bounds separately to $X=V+W$ and taking the infimum gives
\[
 \|FX\|_{L_q(S_q)}\le K_q(X)\le2\mathcal E_q(X).
\]
The cb norm test gives the forward bound. Injectivity follows
from normalization. The induced norms on the image are preserved
by $S_q^d[-]$, so it remains to bound $K_q(X)$ by a multiple of
$\|FX\|_{L_q(S_q)}$ for every $d$.

\subsection{The endpoint}

We prove
\begin{equation}\label{eq:end}
 \kappa K_1(Z)\le \E_s\|(FZ)_s\|_1 .
\end{equation}
We recall the finite-dimensional case of Cadilhac's optimal
factorization \cite[Theorem~4.2 and its proof]{Cad}. We give the
argument to specify the support identities used below.

For a nonzero tuple $Z$ choose a minimizing decomposition $Z=U+V$
for $K_1$ and a norming tuple $X$ with
$H_\infty(X)\le1$ and
$\operatorname{Re}\langle X,Z\rangle=K_1(Z)$.
Both optimizers exist in finite dimensions. Put $A=A_U$, $B=B_V$.
Then
\begin{equation}\label{eq:optimal}
 Z_i=AX_i+X_iB,\quad A_X^2A=A,\quad B_X^2B=B,\quad
 \Tr A+\Tr B=K_1(Z).
\end{equation}
Indeed, the trace-duality bounds are equalities separately for
the two summands. Write the block row of $U$ as $AJ$ with
$JJ^*=\operatorname{supp} A$, and let $T$ be the block row of
$X$. Equality $\operatorname{Re}\Tr AJT^*=\Tr A$ forces
$J^*e=T^*e$ for each unit eigenvector $e$ of $A$ at a positive
eigenvalue. Both vectors have norm at most one and the real part
of their inner product is one. Thus $AT=AJ$ and $TT^*A=A$ by
positivity of $I-TT^*$. The column assertion follows by adjoints.
We may suppose $\Tr A\ge\Tr B$ by applying the argument to the
adjoints and the conjugate scalar system. The latter has the same
constant in \eqref{eq:R} by entrywise conjugation.

For $u>0$ write
\[
 P=\ind_{[u,L_0u]}(A),\qquad Q=\ind_{[0,L_0u]}(B),\qquad
 l=\rank P,\qquad h=\rank(I-Q).
\]
Put $Y_s=(FX)_s$, $W_s=P Y_s Q$. For $l>0$ apply \eqref{eq:R}
to $PX$ with range viewed as $\C^l$. This is where rectangular
matrices enter. Indeed, $P A_X^2 P=P$ by \eqref{eq:optimal} and
$\sum_i X_i^*P X_i\le I$. Parseval gives $\E_s\|P Y_s\|_2^2=l$.
The discarded term $P Y_s(I-Q)$ has rank at most $h$, so
Cauchy--Schwarz gives
\[
 \E_s\|W_s\|_1\ge cl-\sqrt{hl},\qquad \E_s\|W_s\|_2^2\le l .
\]
The inequalities also hold for $l=0$. Call $u$ good if
$h\le c^2l/4$. The compression $M_s=P(FZ)_sQ=AW_s+W_sB$ satisfies
\[
 \|M_s\|_1\ge\Tr A|W_s^*|+\Tr B|W_s|\ge u\|W_s\|_1,\qquad
 \E_s\|M_s\|_2^2\le4L_0^2u^2l .
\]
The first inequality tests against the partial isometry in the
polar decomposition of $W_s$. The last uses the spectral upper
cutoffs on both sides.

Let $N(D,v)$ count singular values of $D$ strictly exceeding $v$.
On good levels split the singular values of $M_s$ at $cu/4$.
By Cauchy--Schwarz and monotonicity under compression,
\[
 \tfrac12 cul\le \E_s\|M_s\|_1
 \le \tfrac14 cul+2L_0u\sqrt{l\,\E_sN((FZ)_s,cu/4)}.
\]
Thus $\E_sN((FZ)_s,cu/4)\ge c^2l/(64L_0^2)$, also for $l=0$.
As $l<4h/c^2$ on the other levels, integrating the ranks gives
\[
 \int_{\rm good}l\,du\ge
 (1-1/L_0)\Tr A-\frac{4}{c^2L_0}\Tr B
 \ge \tfrac12\Tr A\ge K_1(Z)/4.
\]
Now $\|D\|_1=\int_0^\infty N(D,v)\,dv$, which proves \eqref{eq:end}
with the asserted $\kappa$.

\subsection{Dyadic lifting}

For orthonormal systems, the passage from the lower Khintchine
inequality at $1$ to higher exponents below $2$ is a special case
of results of Cadilhac \cite[Theorem~2.6 and Remark~2.7]{Cad}.
We give a direct matrix argument to track a bound uniform in $q$.

\begin{proof}[Completion of the proof of Proposition~\ref{prop:transfer}]
The endpoint follows from \eqref{eq:end} and \eqref{eq:equiv}.
Set $C_0=1/\kappa$. For each tuple $Z$, the functional
$FX\mapsto\langle Z,X\rangle$ on the image has norm at most
$C_0H_\infty(Z)$ in $L_1(S_1)$. By Hahn--Banach and duality there
is a matrix array $Y$ such that
\[
 F^*_{\rm av}Y=Z,\qquad \sup_s\|Y_s\|_\infty\le C_0H_\infty(Z),
 \qquad (F^*_{\rm av}Y)_i=M^{-1}\sum_s\overline{F_{si}}Y_s .
\]
The choice of lift need not depend linearly on $Z$.

Let $1<q<2$ and $p=q/(q-1)$. For $A=A_Z$ and $B=B_Z$ put
$P_j=\ind_{(2^{j-1},2^j]}(A)$ and
$Q_j=\ind_{(2^{j-1},2^j]}(B)$ for integers $j$.
Use subscripts $\le j$ and $<j$ to sum the corresponding
projections. Since $\ker A$ is killed by every $Z_i^*$ and
$\ker B$ by every $Z_i$,
\[
 Z_i=\sum_j (P_jZ_iQ_{\le j}+P_{<j}Z_iQ_j).
\]
Only finitely many terms are nonzero. Both tuples at level $j$
have $H_\infty\le2^j$. Indeed, for either indicated pair $P,Q$
the row square is at most $PA^2P\le 2^{2j}I$, and the column square
at most $QB^2Q\le 2^{2j}I$. Lift each tuple by the endpoint property
and compress the lift by the same $P,Q$ on the left and right.
Compression commutes with $F^*_{\rm av}$ and preserves the tuple.
The two lifts at level $j$ have operator norms at most $C_0 2^j$
and pointwise ranks at most $\rank P_j,\rank Q_j$, respectively.

Their total sum $Y$ lifts $Z$. Let $s=s_l(A\oplus B)$ for
$1\le l\le d$, with singular values in decreasing order.
If $s>0$, choose $2^{a-1}<s\le2^a$. At each point the sum of the
lifts over $j>a$ has rank at most the number of eigenvalues of
$A\oplus B$ exceeding $2^a$, hence less than $l$.
The rest has norm at most $2C_0\sum_{j\le a}2^j=4C_0 2^a\le8C_0s$.
Thus $s_l(Y_t)\le8C_0s$ by the min--max principle. If $s=0$,
the whole lift has rank less than $l$, giving the same inequality.
It follows that
\[
 \|Y_t\|_p\le8C_0(\|A\|_p^p+\|B\|_p^p)^{1/p}
 \le8\,2^{1/p}C_0H_p(Z)
\]
at every point. Hence
\[
 |\langle Z,X\rangle|=|\E_t\Tr Y_t^*(FX)_t|
 \le8\,2^{1/p}C_0H_p(Z)\|FX\|_{L_q(S_q)}.
\]
Taking the supremum over $H_p(Z)\le1$ proves the inverse bound.
\end{proof}

\section{The dimension estimate}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix an integer $r>3\alpha/(1-\alpha)$, put
$\beta=1-\alpha(1+3/r)>0$ and take $k=\lfloor n^\alpha\rfloor$.
The number $M$ in Proposition~\ref{prop:array} satisfies
\[
 M\le D_* k^{1+3/r}\log(2k)^{r+1},\qquad
 D_*=64(r+1)D_{r,\eps}^{\,r+1}.
\]
All logarithms are natural. Set
\[
 T=\log2+\frac{2(r+1)}{e\beta},\qquad
 N_\alpha=\max\big(1,\lceil (D_* T^{r+1})^{2/\beta}\rceil\big).
\]
Since $\log(2k)\le T n^{\beta/(2(r+1))}$, we have $M\le n$
for $n\ge N_\alpha$. Apply Proposition~\ref{prop:transfer} with
$c=h_r$ from \eqref{eq:h} and extend by zero to $\ell_q^n$.
Extension by zero is a complete isometry by the diagonal norm test.

For $n<N_\alpha$, use the first $k$ coordinates followed by zeros.
For all square matrix tuples,
\[
 k^{1/q-1}K_q(X)\le\left(\sum_i\|X_i\|_q^q\right)^{1/q}
 \le k^{1/q}K_q(X).
\]
Indeed $K_q(X)\le\sum_i\|X_i\|_q$ by summing the single-coordinate
tuples. Conversely each $\|X_i\|_q$ is at most $K_q(X)$ by
compressing the block row and column in any decomposition.
By \eqref{eq:equiv} this gives distortion at most $2k$.
Thus, with $\kappa$ as in Proposition~\ref{prop:transfer} for
$c=h_r$, one may take
\[
 C_\alpha=\max\{2N_\alpha,32/\kappa\}.
\]
The same scalar array, up to overall normalization, works at all
matrix levels and all the stated exponents $q$.
\end{proof}

The number of layers depends on $\alpha$. Neither the sample
bound nor the distortion is uniform as $\alpha$ increases to one.
The existence of any fixed positive proportion of the ambient
dimension with uniformly bounded complete distortion, and the
optimal order for a specified distortion, remain unresolved by
this construction.

\paragraph{AI disclosure and formal verification.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI's Codex, using GPT models, developed the arguments,
drafted the manuscript, wrote the Lean code and performed internal
checks. The accompanying Lean~4 development concerns finite matrix
estimates in Section~\ref{sec:array}, including the local trace
test of Lemma~\ref{lem:small} (\texttt{Pisier.detect\_small}),
the product cutoff of Lemma~\ref{lem:product} and the sparse
mixing estimate of Lemma~\ref{lem:large}
(\texttt{Pisier.sparse\_step}).
The complete embedding theorem and
its operator space identifications are proved here on paper.
No formal verification of the full theorem is claimed.

\end{document}